\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\title{Finite low-energy conductance cannot uniformly identify curvature mismatch without a regularity prior}
\author{Lin Tao\\\normalsize Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Different thermal and bias curvatures are a familiar signature of residual interactions in local Fermi-liquid transport. We ask whether finitely many exact low-energy differential conductances can distinguish an incompatible quadratic law from the entire effective class of even, energy-only elastic transmission probabilities. For every fixed finite menu of distinct symmetric-bias and positive-temperature tags, and every interior baseline, we construct one legal smooth transmission per energy scale reproducing all exact data, with a fixed, sufficiently large menu-dependent bound on its second derivative. The construction rests on independence of centered logistic kernels, including coincident higher poles, and a compactly supported Gram right inverse. In contrast, a common local modulus of continuity of curvature and an independently anchored baseline give uniform separation of order the square of the energy scale for a rank-two menu. For an origin H\"older modulus of exponent $\alpha$, the necessary and sufficient growth order of its budget for exact aliasing is $h^{-\alpha}$. Without a baseline anchor, two tags of unequal second moments admit exact aliases even under a fixed smoothness budget; we identify the general affine rank condition and the equal-moment exception. These results concern an effective inverse problem, not microscopic causal scattering realization or a new Fermi-liquid curvature ratio.
\end{abstract}

\section{Question and observation model}
The low-temperature and low-voltage conductance of an interacting quantum impurity can have a quadratic coefficient ratio different from that of an elastic resonance. The symmetric Anderson-model coefficients of Oguri \cite{oguri05,oguri01} and the more general impurity Fermi-liquid theory of Mora et al.\ \cite{mora} give a physical motivation. A comparison to a single bias-matched Lorentzian is not, however, a test against all energy-dependent elastic probabilities. The issue here is whether a finite menu of exact conductances distinguishes the incompatible law \emph{uniformly} over a fixed regularity class. A fixed transmission and a sequence of transmissions drawn from that class are different null hypotheses.

Set $k_B=1$ and write $v=eV/2$ for the half-bias energy, where $V$ is the full symmetric voltage. Denote Planck's constant by $h_{\rm P}$, reserving $h$ for a positive shrinking energy scale. For a fixed measurable transmission $\tau:\R\to[0,1]$, even in $E$, the effective elastic current with degeneracy $s$ is
\[
 I(V,T)=\frac{se}{h_{\rm P}}\int_{\R}\tau(E)
 [f_T(E-v)-f_T(E+v)]\,\dd E,
 \qquad f_T(E)=\frac{1}{1+e^{E/T}}.
\]
The reservoirs have common $T>0$ and chemical potentials $\pm v$. Differentiation is justified by exponentially decaying derivatives locally uniformly in $V$. Division by $se^2/h_{\rm P}$ gives the dimensionless differential conductance
\begin{equation}\label{eq:obs}
 G_\tau(v,T)=\int_{\R}\tau(E)\frac{g_T(E-v)+g_T(E+v)}{2}\,\dd E,
 \qquad g_T(u)=\frac{1}{4T\cosh^2(u/(2T))}.
\end{equation}
In particular $G_1=1$. No temperature or bias dependence of $\tau$ is allowed; in particular we do not differentiate through a self-consistent potential. Its zero-energy conductance, when continuous there, is $\tau(0)$.

Fix $n\ge1$ pairwise distinct tags $(a_j,b_j)$ with $a_j\ge0$, $b_j>0$, and observe at $(v,T)=(ha_j,hb_j)$ as $h\downarrow0$. All tag coordinates are fixed. Write $\mathbf G_h(\tau)$ for the vector of these conductances and
\begin{equation}\label{eq:target}
 y_j(h)=g_0+h^2d_j+r_j(h),\qquad
 d_j=c_v A_j+c_T B_j,\quad A_j=a_j^2,\quad B_j=b_j^2,
 \qquad \norm{r(h)}_\infty=o(h^2).
\end{equation}
Here $0<g_0<1$, the coefficients are signed, and $y$ is the actual data vector, not its truncated expansion. Our mismatch condition is
\begin{equation}\label{eq:mismatch}
 \gamma:=c_T-\mu c_v\ne0,\qquad \mu=\pi^2/3.
\end{equation}
The hypothesis includes $c_v=0$. Until Section~\ref{sec:unanchored}, the baseline is calibrated: every comparator has $\tau(0)=g_0$. Interior slack alone does not imply this restriction.

Changing variables $E=h x$ gives
\begin{equation}\label{eq:kernel}
 K_j(x)=\tfrac12[g_{b_j}(x-a_j)+g_{b_j}(x+a_j)],
 \qquad G_{\tau}(ha_j,hb_j)=\int_{\R}\tau(hx)K_j(x)\,\dd x .
\end{equation}
These kernels are positive, even, and of unit mass, with all absolute moments finite. The substitution $u=(1+e^{-x})^{-1}$ gives
\[
 \int_{\R}e^{tx} g_1(x)\,\dd x
 =\int_0^1 u^t(1-u)^{-t}\,\dd u
 =\Gamma(1+t)\Gamma(1-t)=\frac{\pi t}{\sin\pi t},\quad |t|<1.
\]
Consequently the variance is $\mu$. Shifting and scaling yields the second moment
\begin{equation}\label{eq:q}
 q_j=\int x^2K_j(x)\,\dd x=A_j+\mu B_j>0.
\end{equation}
For a fixed even transmission twice differentiable at zero, with $\kappa=\tau''(0)/2$, this leads to the coefficients $(\kappa,\mu\kappa)$, as justified by the tail estimate below.

\section{Exact finite-menu aliases}\label{sec:alias}
We first show that the full finite-record map has a right inverse on compact, smooth and anchored perturbations. The only constraints on probability here are evenness and real-axis legality.

\begin{lemma}[Centered thermal kernel independence]\label{lem:ind}
The kernels in \eqref{eq:kernel} are linearly independent on every nonempty real open interval.
\end{lemma}
\begin{proof}
Extend $g_b$ meromorphically. Its double poles are at $z_0=i\pi b(2k+1)$, $k\in\mathbb Z$. Since the derivative of $\cosh(z/(2b))$ at $z_0$ is $\pm i/(2b)$, its square is $-(z-z_0)^2/(4b^2)+O((z-z_0)^4)$. Thus
\[
 g_b(z)=-\frac{b}{(z-z_0)^2}+O(1).
\]
For $a>0$ the centered kernel has poles at the distinct real centers $\pm a$ with principal coefficient $-b/2$; for $a=0$ the translates coincide, giving $-b$. Suppose $\sum_j\lambda_jK_j$ vanishes on an interval. The identity theorem extends the relation to the complement of the discrete pole set, which is connected. Among nonzero coefficients choose a tag with smallest $b_*$, and its pole at $a_*+i\pi b_*$. Larger $b$ cannot have a pole that low; smaller $b$ have zero coefficient. Within the $b_*$ group, distinct nonnegative centers prevent any other tag from sharing the chosen real center, including when $a_*=0$. The isolated principal coefficient is nonzero, a contradiction. A higher odd pole of a smaller scale can collide with a first pole of a larger scale, but cannot interfere at the minimum active height. This also covers repeated temperatures and repeated centers separately.
\end{proof}

\begin{theorem}[Exact anchored aliases at fixed curvature budget]\label{thm:alias}
Fix the menu and $g_0\in(0,1)$. For any exact vector $y(h)$ with $z(h)=(y(h)-g_0\one)/h^2$ bounded for small $h$, there exist $h_0>0$, a fixed finite-dimensional space of even smooth compactly supported profiles vanishing near zero, and $\phi_h$ in that space such that
\[
 \tau_h(E)=g_0+h^2\phi_h(E/h),\qquad
 \tau_h(0)=g_0,\quad 0\le\tau_h\le1,\quad
 \mathbf G_h(\tau_h)=y(h)
 \quad(0<h<h_0).
\]
For each fixed $k$ the profile derivatives $\phi_h^{(k)}$ are uniformly bounded. In particular $\norm{\tau_h-g_0}_\infty=O(h^2)$, $\norm{\tau'_h}_\infty=O(h)$ and $\norm{\tau''_h}_\infty=O(1)$.
\end{theorem}
\begin{proof}
Choose a nonnegative even $\chi\in C_c^\infty(\R)$ that vanishes near zero but is positive on some open interval $I\subset(0,\infty)$. For instance, use $\chi(x)=\exp[-1/((|x|-1)(2-|x|))]$ for $1<|x|<2$ and zero elsewhere. Put $\psi_i=\chi K_i$ and define the real symmetric Gram matrix
\[
 M_{ji}=\int\chi K_jK_i,\qquad
 u^\mathsf T M u=\int\chi\Big(\sum_i u_i K_i\Big)^2>0\quad(u\ne0).
\]
The strict inequality follows from Lemma~\ref{lem:ind} on $I$. Hence the matrix is positive definite, without a numerical conditioning hypothesis. Set
\[
 w(h)=M^{-1}z(h),\qquad \phi_h=\sum_i w_i(h)\psi_i.
\]
Then $\int K_j\phi_h=z_j(h)$ exactly. Equation~\eqref{eq:kernel} gives the claimed equality, including every remainder in $y(h)$. For $D\ge\sup_h\norm{z(h)}_\infty$ on a sufficiently small interval, set
\[
 C_k=D\norm{M^{-1}}_{\infty\to\infty}\sum_i\norm{\psi_i^{(k)}}_\infty .
\]
The profile derivative bounds are $C_k$ and the chain rule gives
\[
 \norm{\tau_h-g_0}_\infty\le h^2 C_0,\quad
 \norm{\tau'_h}_\infty\le h C_1,\quad
 \norm{\tau''_h}_\infty\le C_2.
\]
For $h^2 C_0<\min(g_0,1-g_0)$ this is a legal probability globally. It equals the baseline outside a shrinking compact set and in a neighborhood of the origin. A full $C^2$ norm, for example the sum of the three sup norms, is also uniformly bounded.
\end{proof}
The cap $C_2$ is sufficient, not optimized; an arbitrarily small independently imposed cap is not covered. Neither the cap nor the threshold $h_0$ is uniform over menus. Near collisions can make $M^{-1}$ large. The theorem holds for any bounded scaled target, not just \eqref{eq:mismatch}. The aliases even have $\tau_h''(0)=0$; the record is sensitive to the shrinking window away from zero. At each $h$ one and the same probability fits all the tags.

\section{Uniform curvature continuity restores discrimination}
Let $\rho>0$ be fixed. Consider even legal probabilities that are $C^2$ on $[-\rho,\rho]$ and satisfy the shared origin condition
\begin{equation}\label{eq:mod}
 |\tau''(E)-\tau''(0)|\le H|E|^\alpha\quad(|E|\le\rho),
 \qquad 0<\alpha\le1,
\end{equation}
with $H$ fixed independently of $h$ and $\tau$. A uniformly bounded local $C^{2,\alpha}$ norm implies this weaker condition. No regularity outside the local interval is required. Further fixed prior restrictions are permissible.

\begin{lemma}[Uniform expansion]\label{lem:taylor}
For the class satisfying \eqref{eq:mod}, even with a variable baseline $t=\tau(0)$,
\[
 \mathbf G_h(\tau)=t\one+h^2\kappa q+
 O(h^{2+\alpha})+O(e^{-c/h}),\qquad \kappa=\tau''(0)/2,
\]
uniformly, where $c=\rho/\max_j b_j>0$. More generally a fixed common bounded origin modulus $\omega(s)\to0$ as $s\downarrow0$ gives uniform $o(h^2)$ remainder.
\end{lemma}
\begin{proof}
Evenness makes $\tau'(0)=0$. Integrating the curvature difference twice gives, with $D_\alpha=(1+\alpha)(2+\alpha)$,
\[
 |\tau(E)-t-\kappa E^2|\le H|E|^{2+\alpha}/D_\alpha.
\]
Since $|\tau(\rho)-t|\le1$, necessarily
$|\kappa|\le\rho^{-2}+H\rho^\alpha/D_\alpha$.
On $|x|\le\rho/h$ the integrated remainder for tag $j$ is bounded by $Hh^{2+\alpha}m_{j,2+\alpha}/D_\alpha$, with $m_{j,p}=\int |x|^p K_j(x)\,\dd x<\infty$. On the complement the error is bounded by $1+|\kappa|h^2x^2$. The exponential estimate
\[
 K_j(x)\le b_j^{-1}e^{a_j/b_j}e^{-|x|/b_j}
\]
follows from the real $\cosh$ formula. Integrating explicitly over $|x|>L=\rho/h$ bounds the tail by
\begin{equation}\label{eq:tail}
 2e^{a_j/b_j-L/b_j}
 \left[1+|\kappa|h^2(L^2+2b_jL+2b_j^2)\right].
\end{equation}
The bracket is uniformly bounded for $h\le1$ and fixed $H$. This proves the first assertion using unit mass and \eqref{eq:q}. For the common general modulus replace it by its nondecreasing envelope; the local error is at most $E^2\omega(|E|)/2$, and the endpoint argument again bounds $\kappa$. Dominated convergence applied to $x^2 K_j(x)\omega(h|x|)$ on $|x|\le\rho/h$ yields uniform $o(h^2)$; \eqref{eq:tail} applies unchanged. Finiteness of the menu allows uniform constants across tags.
\end{proof}

\begin{theorem}[Anchored quadratic separation]\label{thm:sep}
Assume \eqref{eq:target}--\eqref{eq:mismatch}, the calibrated baseline $t=g_0$ and a common modulus as in Lemma~\ref{lem:taylor}. Suppose the rows $(A_j,B_j)$ have rank two. If the comparator class contains $\tau\equiv g_0$, then
\[
 \inf_\tau\norm{y(h)-\mathbf G_h(\tau)}_\infty=\Theta(h^2).
\]
More precisely the liminf of the left side divided by $h^2$ is at least
\begin{equation}\label{eq:dist}
 D_*=\max_{i,j}\frac{|q_i d_j-q_j d_i|}{q_i+q_j}>0.
\end{equation}
The lower bound does not require the constant comparator.
\end{theorem}
\begin{proof}
For any two tags put $\Delta_{ij}=A_i B_j-A_j B_i$. By direct algebra,
\[
 q_i d_j-q_j d_i=\gamma\Delta_{ij}.
\]
Rank two means at least one such determinant is nonzero. Form the observable
\[
 W_{ij}(G)=q_i(G_j-g_0)-q_j(G_i-g_0).
\]
Under the anchored elastic null it is uniformly $o(h^2)$ by Lemma~\ref{lem:taylor}; for the target it is $h^2\gamma\Delta_{ij}+o(h^2)$. The difference of the observables is at most $(q_i+q_j)\norm{y-\mathbf G_h(\tau)}_\infty$. This proves the lower bound for every pair and hence \eqref{eq:dist}. The constant comparator gives $\norm{y-g_0\one}_\infty=O(h^2)$.
\end{proof}
In fact $D_*=\operatorname{dist}_\infty(d,\R q)$: the constraints $|d_j-\kappa q_j|\le t_0$ are intervals for $\kappa$ with endpoints $(d_j\pm t_0)/q_j$. Their common intersection is nonempty exactly when every pair overlaps, giving \eqref{eq:dist}. Equality of the limiting distance with $D_*$ follows if the prior admits a fixed legal comparator of minimizing curvature $2\kappa_*$; it need not hold for arbitrary tight caps. A rank-one menu has $d\in\R q$ and cannot yield this ratio-only lower bound; higher-order data or additional prior restrictions could still help.

For a single fixed even legal transmission twice differentiable at zero, Peano's Taylor remainder is $o(E^2)$. Integrating that remainder locally and using \eqref{eq:tail} gives the same pointwise quadratic limit. Thus a single fixed anchored transmission cannot fit a rank-two incompatible target along any sequence $h\to0$. Theorem~\ref{thm:alias} instead says $\forall$ fixed menus, $\forall$ sufficiently small $h$, $\exists\tau_h$ in one sufficiently large fixed bounded-$C^2$ class. Interchanging these quantifiers is invalid. No conclusion about increasing menus, varying tag geometry or a continuum of tagged scales follows.

\section{Sharp growth of a H\"older budget}
\begin{theorem}[Regularity threshold]\label{thm:holder}
Under the rank-two, anchored, incompatible hypotheses of Theorem~\ref{thm:sep}, let $H_h$ denote an origin H\"older constant of exponent $\alpha\in(0,1]$ on a fixed $[-\rho,\rho]$ for any exactly matching comparator. Necessarily $H_h=\Omega(h^{-\alpha})$. Conversely, the aliases of Theorem~\ref{thm:alias} satisfy a global H\"older seminorm bound $[\tau_h'']_\alpha\le C h^{-\alpha}$ while retaining a fixed curvature cap. Constants may depend on the menu and target.
\end{theorem}
\begin{proof}
Choose $i,j$ with $\gamma\Delta_{ij}\ne0$ and write $L_{ij}=q_i m_{j,2+\alpha}+q_j m_{i,2+\alpha}>0$. The proof of Lemma~\ref{lem:taylor}, with the variable coefficient $H_h$, bounds the witness remainder. Exact matching gives
\[
 |\gamma\Delta_{ij}|+o(1)\le
 \frac{L_{ij}}{D_\alpha} h^\alpha H_h+
 O\big((1+H_h)h^{-2}e^{-c/h}\big).
\]
Here the endpoint argument bounded $|\kappa_h|$ by $O(1+H_h)$ even without an independent curvature cap. The constant in this tail estimate is independent of $H_h$. Rearranging, the coefficient of $H_h$ is $O(h^\alpha)$ and the remaining exponential term is negligible. This proves necessity. With a fixed local curvature cap the tail has no $H_h$ factor, and for small $h$ one may use the explicit bound $H_h\ge D_\alpha|\gamma\Delta_{ij}|h^{-\alpha}/(2L_{ij})$.

For sufficiency, the uniform bounds on $\phi_h''$ and $\phi_h'''$ bound $[\phi_h'']_\alpha$: split profile distances at one and apply the mean value bound for shorter distances and $2C_2$ for longer distances. The chain rule and change of variables give exactly
\[
 [\tau_h'']_\alpha=h^{-\alpha}[\phi_h'']_\alpha .
\]
This is also an origin-modulus bound. Theorem~\ref{thm:alias} supplies exact equality with fixed $C^2$ budget.
\end{proof}
The order is sharp, not the prefactor. All aliases are individually infinitely differentiable; it is uniform equicontinuity of curvature at the origin, not individual differentiability, that distinguishes the two regimes.

\section{Independent baseline calibration}\label{sec:unanchored}
When $t=\tau(0)$ is not independently fixed, the leading elastic records have both an intercept and curvature. Let $S=\operatorname{span}\{\one,q\}$.

\begin{theorem}[Unanchored criterion and two-tag alias]\label{thm:unanchor}
Suppose \eqref{eq:target}--\eqref{eq:mismatch} and a common origin modulus hold, without anchoring $t$. If $d\notin S$, then the distance to the class is bounded below by a positive constant times $h^2$, and is $\Theta(h^2)$ if the constant $g_0$ is admissible. If $d\in S$, a sufficiently permissive fixed smoothness prior allows $o(h^2)$ residual. In particular for two tags with $q_1\ne q_2$, there are exact aliases under a fixed global $C^{2,\alpha}$ budget. For two tags with $q_1=q_2$, the difference witness works if $d_1\ne d_2$.
\end{theorem}
\begin{proof}
When $d\notin S$, there exists a real row $\ell$ annihilating $\one,q$ but with $\ell\cdot d\ne0$. Lemma~\ref{lem:taylor} implies
\[
 \norm{y(h)-\mathbf G_h(\tau)}_\infty
 \ge h^2\frac{|\ell\cdot d|}{\norm{\ell}_1}-o(h^2).
\]
The constant comparator again proves the upper order bound. If $q_1=q_2$ use $\ell=(1,-1)$.

If $d=\beta\one+\kappa q$, choose a fixed even cutoff $0\le\eta\le1$ smooth and compactly supported in $[-s_0,s_0]$, equal to one near zero. The probability
\[
 \tau_h(E)=g_0+h^2\beta+\kappa E^2\eta(E)
\]
is legal for small enough $s_0,h$ because $g_0$ has slack. Its derivatives and their H\"older norms are uniformly bounded, since the cutoff is fixed. Dominated convergence of $P_j(h)=\int x^2\eta(hx)K_j(x)\,\dd x$ to $q_j$ gives $o(h^2)$ residual.

For two tags with distinct $q$ solve the \emph{exact} equations with $z_j=(y_j-g_0)/h^2$:
\[
 \kappa_h=\frac{z_2(h)-z_1(h)}{P_2(h)-P_1(h)},\qquad
 \beta_h=z_1(h)-\kappa_hP_1(h).
\]
The denominator approaches a nonzero constant; the coefficients converge to the unique limiting solution with columns $\one,q$. Choose $s_0$ using a bound strictly larger than the limiting $|\kappa_h|$; this limit is independent of the cutoff. After reducing $h_0$, the perturbation $|\kappa_h|s_0^2+h^2|\beta_h|$ is below the slack. Thus $g_0+h^2\beta_h+\kappa_h E^2\eta(E)$ is legal, has a fixed smoothness budget and matches both full records exactly by unit kernel mass. Its baseline shift is only $O(h^2)$.
\end{proof}
The invertible two-column transform from $(A,B)$ to $(q,d)$ has determinant $\gamma$. Therefore if $q$ is nonconstant, $d\notin S$ is equivalent to rank three of the rows $(1,A_j,B_j)$. If $q$ is constant the relevant criterion instead is that $d$ be nonconstant (rank two suffices). For distinct two tags with equal $q$, the mismatch ensures $d$ differs: the invertible transform prevents both coordinates from agreeing. For more than two tags, membership in $S$ alone does not prove exact matching, only compatibility at quadratic order. These statements do not guarantee aliases for an arbitrarily restrictive cap.

The anchored witness has an intercept contamination $(q_i-q_j)(t-g_0)$ if the anchor fails. With independent baseline measurement error bounded by $\epsilon_0$, using the measured baseline in $W_{ij}$ adds at most $|q_i-q_j|\epsilon_0$ to the witness error. Conductance errors $\delta$ per tag add at most $(q_i+q_j)\delta$. Thus a common curvature modulus does not substitute for calibration; when $q_i\ne q_j$, errors $o(h^2)$ in the baseline as well as the conductances suffice asymptotically.

\section{Comparison to transport coefficients and an illustrative menu}
In the symmetric Anderson model, Eq.~(48) of Oguri \cite{oguri05} gives the normalized differential conductance, with unit intercept, and negative quadratic corrections of magnitudes
\[
 C_T=\frac{\pi^2[1+2(R-1)^2]}{3\widetilde\Delta^2},\qquad
 C_U=\frac{1+5(R-1)^2}{4\widetilde\Delta^2},\qquad U=eV.
\]
Here $R$ is the Wilson ratio, and $\widetilde\Delta$ the renormalized width. The coefficient for $v=U/2$ is $C_v=4C_U$. At $R=1$ and $R=2$, respectively, the ratios are
\[
\begin{array}{c|cc}
 & R=1 & R=2\\ \hline
 C_T/C_U & 4\pi^2/3 & 2\pi^2/3\\
 C_T/C_v & \pi^2/3 & \pi^2/6
\end{array}
\]
These are already established coefficients, not a new curvature ratio. For completeness, the earlier internal T166 study's matched-resonance comparison can be derived directly here. For the centered Lorentzian probability $\tau(E)=\Gamma_d^2/(E^2+\Gamma_d^2)$, the zero-temperature differential conductance in the symmetric half-bias convention is $\tau(U/2)=1-U^2/(4\Gamma_d^2)+O(U^4)$, while the zero-bias thermal convolution has leading decrease $\mu T^2/\Gamma_d^2$ by the logistic second moment in \eqref{eq:q}. At the common energy scale $T^*$, choosing $\Gamma_d=T^*/\sqrt6$ matches the full-bias coefficient $3/2$ of the $R=2$ curve with $\widetilde\Delta=T^*$; the thermal coefficients are then $2\pi^2$ and $\pi^2$, respectively. At leading order only, the difference in the conductances divided by their shared zero-energy normalization is $\pi^2(T/T^*)^2$. If each normalized reading may have independent additive error of at most $\delta_G$, two scalar error intervals are disjoint when this leading difference exceeds $2\delta_G$, giving $T/T^*>\sqrt{2\delta_G}/\pi$. This calculation is not an exact finite-scale guarantee without remainder control, nor a claim of exact matching between interacting and noninteracting physical spectra. The present result tests a larger effective class instead of this matched resonance, and does not rely on exact equality between an actual interacting spectrum and a Lorentzian. Oguri's displayed symmetric formula has $g_0=1$, outside the two-sided slack hypothesis used here. An interior-baseline interacting example requires independent physical justification, not the insertion or removal of an unverified contact prefactor. More general impurity coefficient dependence is described in Ref.~\cite{mora}.

For a mathematical illustration use one fixed energy unit, $g_0=1/2$, $c_v=-1$, $c_T=-\mu/2$, and two tags $(0,1),(1,1)$. For exact synthetic $r=0$ the anchored quadratic distance constant is
\[
 D_*=\frac{\mu}{2(1+2\mu)}.
\]
If a fixed prior admits the minimizing curvature, this is the limiting scaled distance; otherwise it remains a lower bound. With bounded deterministic errors in either world, disjoint max-norm error neighborhoods are guaranteed when $2\delta<\inf_\tau\norm{y-\mathbf G_h(\tau)}_\infty$. Thus $\delta=o(h^2)$ suffices under the anchored modulus prior, whereas even zero noise cannot distinguish the exact bounded-$C^2$ aliases. This is not a sample-complexity bound or a device precision estimate.

To illustrate basis dependence, two supplementary computations use the four tags $(0,1)$, $(1,1)$, $(0,3)$ and $(1,3)$ with the same coefficients. They include nonzero scaled remainders $h(j+1)/7$ with zero-based $j$. The first uses the Gram proof with the single weight supported at $1<|x|<2$; the second uses four separate compact bumps and a distinct numerical moment check.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Gram basis & Separate bumps\\
\midrule
Scale $h$ & $10^{-12}$ & $10^{-4}$\\
Scaled record residual & $2.53\times10^{-35}$ & $6.12\times10^{-55}$\\
Amplitude upper formula & $4.80\times10^{14}$ & $2.91\times10^3$\\
\bottomrule
\end{tabular}
\end{center}
The amplitudes are numerical evaluations of analytic upper formulas for $\norm{\phi_h}_\infty$, not optimized bounds or equal-scale condition numbers. The conservative Gram amplitude test at $h=10^{-6}$ fails; it does not prove nonexistence. Both checks give $D_*\simeq0.436725147343$ for the four-tag leading vector. They are arbitrary-precision quadrature diagnostics, not interval certificates; exact SPD, exact matching and uniform estimates follow from the proofs, not residual tolerances. All inputs are synthetic.

\section{Related mathematics, limitations and conclusion}
Finite-mixture identifiability is closely related to linear independence of distribution functions, as in Yakowitz and Spragins \cite{yakowitz}. The univariate logistic location--scale family was explicitly treated by Shi, Zheng and Han \cite{shi}: their Lemma 1 states independence of the logistic distribution functions. Density independence follows by integration from $-\infty$, and the centered pairs have disjoint component tags after merging the zero center. Thus Lemma~\ref{lem:ind} is a self-contained pole proof for the needed family, not a claim of first logistic independence. The Gram construction is likewise a standard finite-dimensional inversion of moment functionals; finite integral observations and their resolution limits have a long inverse-problem history, e.g. Backus and Gilbert \cite{backus}. These mixture problems identify a mixing law from an entire function; ours fixes kernels and asks about an unknown bounded transmission from finitely many integrals. The contribution of this work is the joint transport-specific statement: exact interpolation at fixed curvature budget versus uniform quadratic separation under a common local modulus, the sharp H\"older budget exponent, and the exact role of baseline calibration. The literature comparison is focused, not an exhaustive priority claim.

The effective null is wider than a microscopic class constrained by analytic causal scattering, passive Hamiltonian structure, locality or a finite set of internal modes. Pointwise on the real axis, a legal probability defines a unitary matrix with diagonal $\sqrt{1-\tau}$ and off-diagonal $i\sqrt\tau$, but this does not supply such a microscopic realization. Nonzero compact modifications of a constant are not globally real analytic; no theorem is given for a null requiring that property. Nor do these results identify Kondo screening from actual experiments or exclude other interacting mechanisms. The interior slack, fixed menu, independently justified target expansion and fixed-vs-varying quantifiers are material restrictions. Optimizing the curvature cap, treating boundary baselines and deriving physical regularity constraints from a scattering model are open questions here.

For the stipulated effective probability class, finite exact data alone do not certify a curvature mismatch, even with individually smooth probabilities and a bounded second derivative. A common local curvature modulus together with a sufficient tag geometry and baseline information reinstates the quadratic witness at its sharp order.

\paragraph{Reproducibility.} Two independent diagnostic scripts accompany the source, together with instructions and checksums. The analytic arguments require no external numerical or private data.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}